\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Removing pawns on three rows:\\ the second player wins only on the $3\times 3$ board}
\author{Vamshi Jandhyala}
\date{1 December 2026\\[2pt]\small Preprint v1, doi:10.5281/zenodo.24701687; \texttt{github.com/jvvk/mathematics}, tag
\texttt{three-row-pawns-v1}}

\begin{document}
\maketitle

\begin{abstract}
A pawn stands on every point of an $m\times n$ grid. Two players alternately remove one or more pawns, all from a
single row or all from a single column, and the player who cannot move loses. When $m$ and $n$ are not both odd the
winner is known, by symmetry; when both are odd, only finitely many boards have been settled, by computer. We settle
the case of three rows: the second player wins on the $3\times n$ board if and only if $n=3$. For odd $n\ge5$ the
first player wins by removing the top-row pawns from $n-3$ columns. The proof that this leaves a second-player win
describes the second-player wins exactly in a closed family of positions: at most three columns still hold a top-row
pawn, and the counts of the other column types run free. The description is eventually periodic, and checking it is
a statement of Presburger arithmetic, which we verify with an SMT solver for all values of the parameters and
compare with an exact game solver on all $93{,}537{,}258$ positions with at most $320$ pawns.
\end{abstract}

\section{The game and the result}

Pawns (or counters) stand on the points of an $m\times n$ grid; a move removes a nonempty set of pawns lying in one row
or in one column (gaps are allowed); the player who cannot move loses. This is the \emph{two-dimensional Nim} of
Eggleton, Fraenkel and Rothschild, described in Fraenkel's chapter \cite{Fraenkel} (see Ferguson \cite{Ferguson} and
Fraenkel and Herda \cite{FH}). It was rediscovered on MathOverflow by the user witzar in 2014 \cite{MO}, where Zack
Wolske pointed to Fraenkel's account, and as \emph{Nim21} it was computed on sci.math in 2002 \cite{FerryMiakinen}. In graph language it is the game of removing a nonempty star of edges
from $K_{m,n}$ \cite{Kano}.

Gabriel C.\ Drummond-Cole's answer \cite{MO} settles every board with $m$ or $n$ even: if both are even the second
player wins by answering each move with its rotation by a half-turn, and if exactly one is odd the first player
removes a whole line in the odd direction and then plays that strategy. He also observed that the $3\times3$ board is
a second-player win, with no visible symmetry behind it. For odd $m,n\ge3$ the reported values are
computational. Ferry's tables \cite{FerryMiakinen} imply that $3\times3$ is lost for the player to move and give the winning
opening on Fraenkel's $3\times5$ board, ``take 2 of 5''; the Codeforces thread \cite{CF} reports first-player wins on
$3\times9$, $3\times 11$, $3\times13$, $5\times7$, $5\times9$, a second-player win on $5\times5$, and a comment
there by ifsmirnov reports the same opening, and its uniqueness, on the three-row boards tested. What is new here is a proof for every $n$.

\begin{theorem}\label{thm:main}
On the $3\times n$ board the second player wins if and only if $n=3$. For odd $n\ge5$ a winning first move removes the
pawns of one row from $n-3$ of the columns.
\end{theorem}

For $n=1$ the first player takes the column; for even $n$ she removes a row of $n$ pawns and wins by the half-turn
strategy on the remaining $2\times n$ board; $n=3$ is Drummond-Cole's case. So Theorem~\ref{thm:main} is the case of
odd $n\ge5$, and it follows from the next theorem. Since the order of the columns plays no part in the game, we
describe a position by the multiset of its columns, each a subset of the rows $\{A,B,C\}$; write $F_f$ for $f$ full
columns and $D_d$ for $d$ columns $\{B,C\}$.

\begin{theorem}\label{thm:T}
For every $j\ge0$ the position $F_3+D_{2j}$ is a second-player win.
\end{theorem}

The move in Theorem~\ref{thm:main} takes the $3\times n$ board to $F_3+D_{n-3}$, and $n-3$ is even. For $n=5,7,9$
exhaustive search shows it is the only winning first move up to symmetry. Figure~\ref{fig:move} shows it for $n=7$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.62cm,y=0.62cm]
  \foreach \c in {1,...,7} { \foreach \r in {1,2,3} { \fill[black!75] (\c,\r) circle (0.16); } }
  \foreach \r/\l in {3/A,2/B,1/C} \node[left] at (0.4,\r) {\small $\l$};
  \node at (4,-0.1) {\small $3\times7$};
  \draw[->,thick] (8.1,2) -- (9.4,2) node[midway,above] {\small move};
  \begin{scope}[xshift=9.6cm]
  \foreach \c in {1,...,7} { \foreach \r in {1,2} { \fill[black!75] (\c,\r) circle (0.16); } }
  \foreach \c in {1,2,3} \fill[black!75] (\c,3) circle (0.16);
  \foreach \c in {4,...,7} \draw[black!40] (\c,3) circle (0.16);
  \draw[orange!80!black,thick,rounded corners] (3.6,2.65) rectangle (7.4,3.35);
  \node at (4,-0.1) {\small $F_3+D_4$: a second-player win};
  \end{scope}
\end{tikzpicture}
\caption{The winning first move on $3\times7$: remove the four top-row pawns on the right, all from row $A$.}
\label{fig:move}
\end{figure}

\section{Two rows}

The second player's replies from $F_3+D_{2j}$ lead into positions where row $A$ is almost empty, so the two-row game
is the base of everything. A position with pawns only in rows $B$ and $C$ is described by the numbers $b$, $c$, $d$
of columns $\{B\}$, $\{C\}$ and $\{B,C\}$.

\begin{lemma}\label{lem:two}
A two-row position is a second-player win if and only if $b=c$ and $d$ is even.
\end{lemma}

\begin{proof}
If $b=c$ and $d$ is even, the second player answers each move by the same move with $B$ and $C$ exchanged,
pairing the $\{B\}$ columns with the $\{C\}$ columns and the $\{B,C\}$ columns among themselves; the position after his
reply again has $b=c$ and $d$ even. Otherwise there is a move to such a position. If $d$ is even and $b>c$, remove
row $B$'s pawns from $b-c$ of the $\{B\}$ columns (symmetrically if $c>b$). If $d$ is odd and $b=c$, remove a
$\{B,C\}$ column. If $d$ is odd and $b>c$, remove row $B$'s pawns from $b-c-1$ columns $\{B\}$ and from one column
$\{B,C\}$, which turns it into a $\{C\}$ column: then the counts are $c+1$, $c+1$ and $d-1$ (symmetrically if $c>b$).
\end{proof}

\section{The family of positions and the certificate}

Call a column an \emph{$A$-column} if it holds a pawn of row $A$; its type is one of $A$, $AB$, $AC$, $ABC$.

\begin{definition}
Let $\mathcal U$ be the set of positions with at most three $A$-columns. Such a position is a pair $(K;b,c,d)$, where
the \emph{core} $K$ is the multiset of its $A$-columns ($35$ possibilities) and $b,c,d\ge0$ count the columns $\{B\}$,
$\{C\}$ and $\{B,C\}$.
\end{definition}

No move creates an $A$-column, so $\mathcal U$ is closed under moves, and $F_3+D_{2j}\in\mathcal U$. In
coordinates the moves are: from a non-core column, $b\mapsto b-1$, $c\mapsto c-1$, or one $\{B,C\}$ column becomes
$\{B\}$, $\{C\}$ or empty; from a core column, any proper subset of it, which either stays in the core or moves to the
counts; in row $A$, the deletion of $A$ from a nonempty set of core columns; and in row $B$ (symmetrically $C$), the
deletion of $B$ from some core columns, from $x$ columns $\{B\}$ and from $y$ columns $\{B,C\}$, giving
$(K';b-x,c+y,d-y)$, with not everything zero. The moves in rows $B$ and $C$ are the only ones that change the counts
by unbounded amounts, and they change them linearly.

A computer search over $\mathcal U$ (Section~\ref{sec:verify}) shows a clear structure: for each core $K$ the
second-player wins lie on the diagonals $c-b=k$ with $|k|\le7$, and on each diagonal the set of $(b,d)$ is
eventually periodic in $b$ and in $d$, with period $1,2,4,6,8,12$ or $24$ and threshold at most $16$. For the empty
core this is Lemma~\ref{lem:two}. For the core $ABC^3$ of Theorem~\ref{thm:T} the period is $8$ on the
diagonals $k\ne0$ and $4$ on $k=0$. Writing these sets down gives a candidate family:

\begin{definition}
$\mathcal Q\subset\mathcal U$ is the set of $(K;b,c,d)$ such that $k=c-b$ is one of the $144$ listed diagonals of $K$
and the reduced pair $(\bar b,\bar d)$ is one of its listed cells, where $\bar x=x$ for $x<N$ and
$\bar x=N+((x-N)\bmod p)$ otherwise, with the period $p$ and the thresholds $N=N_b,N_d$ of that diagonal. The data
($2{,}757$ cells in all) are in the file \texttt{verify/certificate/candidate.json}.
\end{definition}

\begin{proposition}\label{prop:cert}
(i) No move leads from a position of $\mathcal Q$ to a position of $\mathcal Q$. (ii) Every position of
$\mathcal U\setminus\mathcal Q$ has a move to a position of $\mathcal Q$. (iii) $F_3+D_d\in\mathcal Q$ for every even
$d\ge0$.
\end{proposition}

The unbounded existential move parameters $x,y$ of row moves are eliminated by hand before the solver is called.

\begin{lemma}\label{lem:row}
Fix a core $K$, a set of $h$ of its columns containing $B$, the resulting core $K'$, and a diagonal $k$ of $K'$. Put
$t=k-(c-b)$. A row-$B$ move from $(K;b,c,d)$ that deletes $B$ from exactly those core columns and lands on the
diagonal $c'-b'=k$ exists if and only if $t+h>0$ and some integer $b'$ satisfies
$\max(c-k,\,0,\,-k)\le b'\le\min(c-k+t,\ c-k+d)$; the targets are then exactly $(K';b',b'+k,d+c-k-b')$ for these $b'$.
\end{lemma}

\begin{proof}
The move deletes $B$ from $x$ columns $\{B\}$ and $y$ columns $\{B,C\}$, so $(b',c',d')=(b-x,c+y,d-y)$ with
$0\le x\le b$, $0\le y\le d$ and $x+y+h>0$. The target diagonal $c'-b'=k$ means $x+y=t$; then $b'=c-k+y$ and
$d'=d-y=d+c-k-b'$. The conditions $y\ge0$, $y\le d$, $x=t-y\ge0$ and $x\le b$ become $b'\ge c-k$, $b'\le c-k+d$,
$b'\le c-k+t$ and $b'\ge0$; $c'=b'+k\ge0$ gives $b'\ge-k$; and $x+y+h>0$ becomes $t+h>0$.
\end{proof}

On a diagonal of $\mathcal Q$ the target condition is $b'\in\beta$ and $d'=W-b'\in\delta$, where $W=d+c-k$ and each of
$\beta,\delta$ is either a single value or a ray $\{x\ge h,\ x\equiv r\pmod p\}$. If $\beta=\{h_b\}$, the condition is
$h_b$ in the interval of Lemma~\ref{lem:row} and $W-h_b\in\delta$; if $\delta=\{h_d\}$, it is $b'=W-h_d$ in the interval
and $W-h_d\in\beta$. Otherwise $b'\equiv r_b\pmod{p_b}$ and $b'\equiv W-r_d\pmod{p_d}$; write $P=\operatorname{lcm}(p_b,p_d)$
and let $R$ run over the residues modulo $P$ that are $\equiv r_b\pmod{p_b}$. For each $R$ the second congruence is the
fixed condition $W-R\equiv r_d\pmod{p_d}$, and the feasible $b'\equiv R\pmod P$ form the interval
$\max(L,h_b)\le b'\le\min(U,W-h_d)$, with $L,U$ the bounds of Lemma~\ref{lem:row}. The least $b'\equiv R$ that is at
least $\max(L,h_b)$ is the larger of the least such values above $L$ and above $h_b$, so a feasible $b'$ exists if and
only if both of these are at most $\min(U,W-h_d)$: four linear inequalities. The checker encodes exactly these cases. Row $C$ is the
mirror image. As a mechanical check of the encoding, a separate program compares the checker's formula with a literal
enumeration of every move into $\mathcal Q$ on all $62{,}863$ positions of $\mathcal U$ with at most $30$ pawns.

Each statement quantifies over the integers $b,c,d$ and the move parameters $x,y$, and every condition in it is a
linear equation or inequality or a congruence modulo a fixed integer, so each is a sentence of Presburger
arithmetic, a decidable theory. We decide them with the SMT solver Z3 \cite{Z3}: for each core and each source region (a diagonal, a residue class of $b$ and of
$d$, or a single exceptional value), with ``has a move into $\mathcal Q$'' the disjunction over all legal moves of every
type, no position satisfies ``in $\mathcal Q$'' exactly when it
satisfies ``has a move into $\mathcal Q$'', which is (i) and (ii) together. There are $249$ source regions; $186$ are refuted directly and the rest after splitting into
$147{,}312$ residue cases, all unsatisfiable. The check of (iii) is a single query. No bound on $b$, $c$ or $d$ is
used anywhere.

\begin{proof}[Proof of Theorem~\ref{thm:T}]
Every move lowers the number of pawns, so the game on $\mathcal U$ ends. Let $\mathcal P$ be its set of
second-player wins. We show $\mathcal Q=\mathcal P$ by induction on the number of pawns. A position with no pawns
lies in $\mathcal Q$ by (ii), since it has no move, and in $\mathcal P$. For a position $s$ with more pawns, if
$s\in\mathcal Q$ then by (i) every move leads outside $\mathcal Q$, hence by induction outside $\mathcal P$, so
$s\in\mathcal P$; if $s\notin\mathcal Q$ then by (ii) some move leads into $\mathcal Q=\mathcal P$, so
$s\notin\mathcal P$. Now (iii) gives $F_3+D_{2j}\in\mathcal P$.
\end{proof}

\begin{remark}
Positions with at most one $A$-column have a short description, which is the restriction of $\mathcal Q$: with
$E(b,c)$ meaning $|b-c|=1$ and $\min(b,c)$ even, the position is a second-player win exactly when, for the core
$\varnothing$, $b=c$ and $d$ is even; for $A$, $d=0$ and $E(b,c)$, or $b=c$, $d$ odd and ($d\ge3$ or $b$ odd); for $AB$,
$c=b+2$ and $d$ even; for $AC$, $b=c+2$ and $d$ even; for $ABC$, $E(b,c)$ and $d$ odd. With two or three $A$-columns
the sets are no longer this simple; that is why the proof uses the certificate.
\end{remark}

\section{Verification}\label{sec:verify}

\begin{itemize}
\item \emph{Exact solver.} A C++ program computes the second-player wins of $\mathcal U$ for every position with at
most $T$ pawns (the set is closed under moves because every move lowers the pawn count). It agrees with an
independent Python solver for the full game (positions as multisets of columns up to row permutations) on all
$6{,}746$ positions of $\mathcal U$ with $b,c\le6$, $d\le4$ and at most $18$ pawns. With $T=320$ it confirms Theorem~\ref{thm:T} for $2j\le154$, that is, Theorem~\ref{thm:main}
for odd $n\le157$.
\item \emph{The family $\mathcal Q$ against the solver.} A separate program evaluates membership in $\mathcal Q$ from
\texttt{candidate.json} and compares it with the solver on all $93{,}537{,}258$ positions of $\mathcal U$ with at most
$320$ pawns: they agree everywhere. A suite of planted errors (in the solver's move rules, the audit's periodic
reduction, the data of $\mathcal Q$ and the independent solver) is rejected in full.
\item \emph{The certificate.} The Z3 checker of Proposition~\ref{prop:cert} reruns from the release folder in about
five minutes and prints \texttt{CERTIFICATE PASS}.
\end{itemize}

\paragraph{Acknowledgements and AI use.}
The game is Eggleton, Fraenkel and Rothschild's \cite{Fraenkel,FH}, rediscovered by witzar \cite{MO}; the even cases and $3\times3$ are Drummond-Cole's answer, the reference
to Fraenkel is Wolske's comment, and the small odd boards were computed in \cite{FerryMiakinen,CF}. The work was done
with AI assistance. Claude (Anthropic) found the reduction to the cores, wrote the solvers and the audit programs,
observed the periodic structure, and wrote this note. Codex (OpenAI) proved the one-$A$-column description of the
Remark by hand, built the family $\mathcal Q$ from the solver's output and wrote the Z3 checker. The author is
responsible for the content.

\end{document}